\documentclass[10pt,twocolumn]{article}
\usepackage[letterpaper,margin=0.72in,columnsep=0.25in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,booktabs,array,graphicx}
\IfFileExists{newtxtext.sty}{\usepackage{newtxtext,newtxmath}}{\usepackage{txfonts}}
\usepackage{microtype,xcolor}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\usepackage{cleveref,balance}
\hypersetup{pdftitle={Chirality signs from two scalar ground energies on the sphere},pdfauthor={Mark Gladden},pdfsubject={C156 / CXS61-04h, narrow research manuscript}}
\graphicspath{{figures/}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}

\newtheorem{corollary}{Corollary}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\sgn}{sgn}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\spec}{spec}

\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\trn}{\tr_2}
\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\D}{\mathcal D}
\newcommand{\I}{\mathcal I}
\title{Chirality signs from two scalar ground energies on the sphere}
\author{Mark Gladden\\\small EQP AI, independent research laboratory\\\small\href{https://eqp.ai}{eqp.ai}}
\date{6 November 2026}
\begin{document}
\twocolumn[\maketitle
\begin{abstract}
We study the difference of two ground energies obtained by applying scalar loads with opposite relative phases to a known family of smooth $\mathrm{SU}(2)$ connections on the unit sphere. Three possibly overlapping radial profiles multiply three constant unit axes. The leading response is the axis determinant times a signed integral of a scalar Green determinant and the ordered three-profile determinant. Nonnegative profile determinants, together with a quantitative positive witness on three separated windows, imply the correct chirality sign for sufficiently small positive connection strength and load, uniformly over bounded radial scalar backgrounds. Factoring exact symmetry zeros before estimating the remainder makes this noiseless conclusion uniform as chirality and phase approach zero. We also construct smooth nonnegative profiles with equal masses, increasing centroids, first-order stochastic order, and identical six-component supports for which the true small-parameter energy response has the opposite sign. Classical equilibrium chiral-response mechanisms motivate the problem; the result concerns a sufficient determinant criterion and a limitation of stochastic ordering, not a general magnetic-texture reconstruction principle. The spherical realization and finite-load argument are ordinary analytic proofs, not an end-to-end formal verification.
\end{abstract}\vspace{0.8em}]

\section{Introduction}\label{sec:intro}
Under which spatial profile assumptions does a prescribed difference of two scalar ground energies have a rigorously calibrated chirality sign? Our model is a connection Laplacian on the round sphere, perturbed by two scalar controls with opposite relative phases. A common unknown scalar offset cancels. The spatial profiles need not be known exactly, but belong to an oriented class with quantitative amplitude, separation, and positivity bounds. The main result identifies a sufficient determinant condition for overlapping profiles and gives a sufficiently small finite-load guarantee. A smooth counterexample shows that ordering the profiles by first-order stochastic dominance does not suffice.

A scalar triple product can appear in an equilibrium observable without fixing that observable's sign. Tatara and Kohno derived a persistent current from noncommutative three-spin algebra; their propagation factor includes $\cos(k_F L)$~\cite{tatara}. Dos Santos Dias et al. developed chirality-driven orbital magnetic moments and discussed the electronic-structure information needed to interpret the sign of their topological orbital magnetization ratio~\cite{dias}. Grytsiuk et al. derived chiral contributions to total energy and reported opposite orbital susceptibilities in FeGe and MnGe~\cite{grytsiuk}. More recently, Lounis studied Zeeman-field-induced three-spin interactions through a grand-potential expansion~\cite{lounis}. The three-insertion Green chain, ordered and reversed spin products, and cubic Pauli trace are already present in Tatara and Kohno. Here the question is whether below-gap scalar Green positivity and an oriented spatial-profile determinant force a positive coefficient that survives sufficiently small finite loads.

This is a mathematical connection model. Its axes are parameters of an $\mathfrak{su}(2)$ connection, not a stipulated microscopic exchange magnetization. The connection Hamiltonian with real scalar loads preserves quaternionic time reversal; an exchange term proportional to a fixed magnetization dotted with Pauli matrices has different symmetry. A laboratory interpretation needs an additional microscopic derivation. Nonperturbative cluster scattering~\cite{ishizuka}, weak-coupling topological Hall response~\cite{nakazawa}, and geometric classifications of magnetic textures~\cite{shinada} concern related algebra and geometry with different observations and assumptions.

The proof uses classical principal solutions and Green functions~\cite{clark}, determinant antisymmetrization, and analytic perturbation. Determinant composition and total positivity have a substantial earlier history~\cite{johnson,forrester}. The condition below assumes only ordered third-order profile determinants, not all lower minors required for a full total-positivity assertion. The implication from likelihood-ratio order to stochastic order is classical~\cite{dumbgen}. Our third-order-only condition and the labeled stochastic order below are incomparable; neither is a replacement for full total positivity.

\section{Model and observation}\label{sec:model}
Use polar angle $t\in(0,\pi)$, an oriented azimuth $\phi\in\R/(2\pi\mathbb Z)$, and radial measure $\dd\mu=\sin t\dd t$. Fix compact intervals
\begin{equation}\label{eq:supports}
S_L<K<S_R\Subset(0,\pi),
\end{equation}
where $<$ means strict separation. Let $f_1,f_2,f_3$ be smooth nonnegative functions supported in $K$ with $\sum_j f_j\leq1$. Let $n_j\in\R^3$ be unit vectors and put
\begin{equation}\label{eq:connection}
v(t)=\sum_{j=1}^3 f_j(t)n_j,\quad
\chi=\det[n_1\ n_2\ n_3],\quad
A=i\alpha(v\cdot\sigma)\dd\phi .
\end{equation}
We use $D_A=\mathrm d+A$. Here $\sigma$ are the Pauli matrices, and $\trn=\tfrac12\tr$. Because the profiles vanish near both poles, $A$ is a smooth global connection on the trivial rank-two bundle with its fixed determinant trivialization.

Let $u$ be a smooth real radial function on the sphere with $|u|\leq B$, and let $c\in\R$ be an arbitrary common offset. The source shapes satisfy
\begin{equation}\label{eq:sources}
\begin{gathered}
0\leq a,b\leq1,\quad \supp a\subset S_L,\quad\supp b\subset S_R,\\
\int a\dd\mu\geq m_L>0,\qquad \int b\dd\mu\geq m_R>0 .
\end{gathered}
\end{equation}
They are smooth and are reproduced identically in the two observations, which have opposite relative phases $+\theta$ and $-\theta$. For $0<\theta<\pi$, define
\begin{equation}\label{eq:energy}
\begin{aligned}
W_\theta&=a(t)\cos\phi+b(t)\cos(\phi+\theta),\\
H_{\alpha,d,\theta}&=D_A^*D_A+c+u+dW_\theta,\\
E_\theta(\alpha,d)&=\inf\spec H_{\alpha,d,\theta},\\
\Delta(\alpha,d,\theta)&=E_{-\theta}(\alpha,d)-E_\theta(\alpha,d).
\end{aligned}
\end{equation}
The operator is the selfadjoint realization of the closed magnetic form on $H^1(S^2;\C^2)$. No additional endpoint extension is selected. The offset $c$ cancels in $\Delta$ and is henceforth set to zero. A common unknown azimuth phase also cancels by rotational symmetry.

With $\D(t)=\csc^2t$ the exact unloaded expression is
\begin{equation}\label{eq:exactH}
-\Delta_{S^2}+u+2\alpha\D(v\cdot\sigma)(-i\partial_\phi)
+\alpha^2\D|v|^2I.
\end{equation}
In particular,
\begin{equation}\label{eq:cross}
|v|^2=\sum_j f_j^2+2\sum_{i<j}f_if_j(n_i\cdot n_j).
\end{equation}
The Gram cross terms cannot be omitted when profiles overlap. The measurement is a ground energy, not an arbitrary spectral average. Spectral-cluster means enter only as an analytic tool and are identified with that energy below.

\section{The sign criterion}\label{sec:main}
Let
\begin{equation}\label{eq:reference}
\begin{aligned}
h_0&=-\frac1{\sin t}\partial_t(\sin t\,\partial_t)+u,\\
h_0p_0&=\lambda_0p_0,\quad p_0>0,\quad\int p_0^2\dd\mu=1,\\
Q_0&=h_0-\lambda_0+\D,
\end{aligned}
\end{equation}
and denote the Green kernel of $Q_0^{-1}$ relative to $\mu$ by $K_0$. For $t_1<t_2<t_3$, write
\begin{equation}\label{eq:F}
F(t_1,t_2,t_3)=(f_j(t_i))_{i,j=1}^3.
\end{equation}
Define
\begin{equation}\label{eq:functional}
\begin{aligned}
C_0&=\langle ap_0,Q_0^{-1}bp_0\rangle,\\
\I[f;u]&=\int_{t_1<t_2<t_3}\det[K_0(t_i,t_j)]\det F
             \prod_{i=1}^3\D(t_i)\dd\mu(t_i),\\
J_0&=8C_0\I[f;u].
\end{aligned}
\end{equation}
All integrals are finite because the insertions have compact interior support. Section~\ref{sec:green} proves $C_0>0$ and positivity of every ordered Green determinant.

\begin{theorem}[Two-energy sign under overlap]\label{thm:main}
Assume the model of Section~\ref{sec:model}. Suppose
\begin{equation}\label{eq:positive}
\det F(t_1,t_2,t_3)\geq0\quad(t_1<t_2<t_3)
\end{equation}
and that fixed separated compact windows $J_1<J_2<J_3$ in $K$, each of positive length, satisfy
\begin{equation}\label{eq:witness}
\det F(t_1,t_2,t_3)\geq\delta_F>0\quad(t_i\in J_i).
\end{equation}
There are positive constants $j_*,\alpha_*,d_*$ depending only on $B$, the intervals, $m_L,m_R$, and $\delta_F$ such that, for every admissible choice of profiles, sources, radial background and unit axes,
\begin{equation}\label{eq:main}
\begin{gathered}
0<\alpha\leq\alpha_*,\quad0<d\leq d_*,\quad0<\theta<\pi,\\
\sgn\Delta=\sgn\chi,\qquad
|\Delta|\geq\alpha^3|\chi|\sin\theta\,j_*d^2.
\end{gathered}
\end{equation}
At $\chi=0$, $\Delta=0$ exactly. More precisely,
\begin{equation}\label{eq:factored}
\Delta=\alpha^3\chi\sin\theta\,d^2(2J_0+r),\qquad
|r|\leq C_\alpha\alpha^2+C_dd^2,
\end{equation}
with uniform constants and $J_0\geq j_*>0$.
\end{theorem}
The theorem is small in both connection strength and load. It needs no lower nonzero bound on $|\chi|$ or $\sin\theta$ in the noiseless setting. Its profile assumptions are oriented calibration, not calibration-free texture recovery. The determinant condition is sufficient; no necessity claim is made.

\begin{corollary}[A fully overlapping family]\label{cor:family}
Let $\beta$ be a smooth compact envelope in $K$, $0\leq\beta\leq1$, and let $z>0$ be smooth and strictly increasing. Then
\begin{equation}\label{eq:family}
f_j(t)=\frac{\beta(t)z(t)^{j-1}}{1+z(t)+z(t)^2},\qquad j=1,2,3,
\end{equation}
satisfies \eqref{eq:positive}. If $\beta\geq\beta_0>0$ on the windows, $z\leq z_{\max}$ there, and successive interwindow increments are at least $\delta_{12},\delta_{23}>0$, one may take
\begin{equation}\label{eq:deltaF}
\delta_F=\frac{\beta_0^3\delta_{12}\delta_{23}(\delta_{12}+\delta_{23})}
                   {(1+z_{\max}+z_{\max}^2)^3}.
\end{equation}
All three supports coincide, and all three profiles are positive wherever $\beta$ is positive.
\end{corollary}
Indeed, the determinant is exactly
\begin{equation}\label{eq:vander}
\det F=\prod_{i=1}^3\frac{\beta(t_i)}{1+z(t_i)+z(t_i)^2}
          \prod_{i<j}\bigl(z(t_j)-z(t_i)\bigr).
\end{equation}
This is ordinary Vandermonde algebra. Figure~\ref{fig:profiles} illustrates the class; the theorem depends on the stated bounds, not on exact knowledge of $z$ or $\beta$.

\begin{figure}[tb]
\centering\includegraphics[width=\columnwidth]{positive_profiles.pdf}
\caption{An illustrative common-support family from \eqref{eq:family}. The three functions sum to the envelope $\beta$. The shaded windows lie where $\beta>0$ and are strictly separated. For the increasing $z(t)=\tan(t/2)$, every ordered profile determinant is nonnegative by \eqref{eq:vander}. Curves are evaluations of the displayed formula, not spectral simulations.}\label{fig:profiles}
\end{figure}

\section{Ordinary spherical realization}\label{sec:green}
We give the endpoint and source normalization explicitly. This uses classical Sturm--Liouville tools rather than a new endpoint theory; see also the principal-solution treatment in Ref.~\cite{clark} and the distinct functional-determinant settings of Refs.~\cite{lesch,kirsten}.

\subsection{The reference ground and its gap}
The compact scalar operator $-\Delta_{S^2}+u$ has a simple positive ground state. Rotational invariance and uniqueness make it radial, and the Rayleigh principle gives $-B\leq\lambda_0\leq B$. Let $k_1$ be the heat kernel of the ordinary unit sphere at time one and define
\begin{equation}\label{eq:heat}
r_B=e^{-2B}\frac{\min k_1}{\max k_1}>0,\quad
p_*=\frac{r_B}{\sqrt2},\quad \kappa_0=2r_B^2.
\end{equation}
Heat-kernel comparison bounds the kernel of $e^{-(-\Delta+u)}$ between $e^{-B}k_1$ and $e^Bk_1$. Apply this to the positive ground eigenfunction at two points; the common integral and eigenvalue factors cancel, giving $\min p_0/\max p_0\geq r_B$. Radial normalization implies $p_0\geq p_*$.

Write $H_0=-\Delta_{S^2}+u$ for the full scalar operator. With the radial $p_0$ extended to the sphere, the ground transform is
\begin{equation}\label{eq:groundtransform}
\langle p_0g,(H_0-\lambda_0)p_0g\rangle
=\int p_0^2|\nabla g|^2\dd\mathrm{vol},
\end{equation}
where the inner product and volume measure are both on the full sphere. The radial normalization of $p_0$ does not affect this identity. Comparing weighted and unweighted variances and using the sphere's Poincar\'e gap two gives a scalar gap at least $2(\min p_0/\max p_0)^2\geq\kappa_0$. Thus the spin Hamiltonian at $\alpha=d=0$ has an isolated rank-two ground cluster. No derivative norm of $u$ enters the estimate.

\subsection{Pole regularity and the exact Green kernel}
Put $s=\log\tan(t/2)$ and $\rho(s)=\sin t=\operatorname{sech}s$. Then $\dd\mu=\rho^2\dd s$ and
\begin{equation}\label{eq:conformal}
Q_0=\rho^{-2}L,\quad L=-\partial_s^2+1+V_0,\quad
V_0=\rho^2(u-\lambda_0).
\end{equation}
This is an expression-level transformation; the physical Hilbert space is $L^2(\rho^2\dd s)$, not unweighted $L^2(\dd s)$. If $h(s)=p_0(t(s))$, then $h''=V_0h$. For compactly supported $y$,
\begin{equation}\label{eq:oneD}
\int(|y'|^2+V_0|y|^2)\dd s
=\int h^2|(y/h)'|^2\dd s.
\end{equation}
Hence $L\geq1$ in the unweighted form sense. Also $Q_0\geq I$ in the physical space, because $h_0-\lambda_0\geq0$ and $\D\geq1$.

The left and right regular solutions are constructed by
\begin{equation}\label{eq:jost}
\begin{aligned}
q(s)&=e^s+\int_{-\infty}^s\sinh(s-y)V_0(y)q(y)\dd y,\\
r(s)&=e^{-s}+\int_s^\infty\sinh(y-s)V_0(y)r(y)\dd y.
\end{aligned}
\end{equation}
Since $|V_0|\leq2B\operatorname{sech}^2s$, multiplication of the first equation by $e^{-s}$ leaves a Volterra kernel bounded by $1/2$. Its $k$th iterate is bounded by $(\tfrac12\int|V_0|)^k/k!$. The analogous right estimate proves convergence, differentiation, and uniqueness. In particular,
\begin{equation}\label{eq:asymptotics}
\begin{aligned}
q,q'&=e^s(1+O(e^{2s}))&& (s\to-\infty),\\
r,-r'&=e^{-s}(1+O(e^{-2s}))&& (s\to+\infty).
\end{aligned}
\end{equation}
Smoothness of the spherical ground gives positive limits of $h$ and $h'=O(e^{-2|s|})$. With $\tau=h'/h$,
\begin{equation}\label{eq:flux}
(yy'-\tau y^2)'=(y'-\tau y)^2+y^2
\end{equation}
for $y=q,r$. Integration from the regular endpoint gives a strictly positive left flux for $q$ and a strictly negative right flux for $r$. Neither solution can vanish. Thus $q,r>0$, $q'/q>\tau>r'/r$, and
\begin{equation}\label{eq:wronskian}
\Omega=q'r-qr'=\sin t(q_t r-qr_t)>0
\end{equation}
is constant. At a pole the regular solution is proportional to the distance to that pole. The other solution, obtained by reduction of order, behaves like inverse distance and has divergent angular form energy. The constructed solutions therefore select exactly the physical Friedrichs domain.

The derivative jump now verifies
\begin{equation}\label{eq:green}
K_0(t,s)=\frac{q(\min(t,s))r(\max(t,s))}{\Omega}.
\end{equation}
The same kernel solves $Q_0K_0=\delta/\rho^2$ in conformal coordinates and is integrated against $\rho^2\dd s=\dd\mu$. This accounts for the source measure. For exterior sources,
\begin{equation}\label{eq:Csource}
C_0=\frac{A_LA_R}{\Omega}>0,\quad
A_L=\int ap_0q\dd\mu,\quad A_R=\int bp_0r\dd\mu.
\end{equation}
On any finite interval whose endpoints lie outside the sources, the fluxes in \eqref{eq:flux} give exact signed Robin data. This is an exact restriction of regular solutions, not an approximate pole truncation.

\begin{lemma}[Ordered Green determinant]\label{lem:minor}
For $t_1<t_2<t_3$, put
\begin{equation}\label{eq:forward}
G(t,s)=\frac{q(t)r(s)-r(t)q(s)}{\Omega}\quad(t>s).
\end{equation}
Then $G(t,s)>0$ and
\begin{equation}\label{eq:minor}
\det[K_0(t_i,t_j)]
=\frac{q(t_1)r(t_3)}{\Omega}G(t_2,t_1)G(t_3,t_2)>0.
\end{equation}
\end{lemma}
\begin{proof}
The scale coordinate $q/r$ has derivative $\Omega/(\sin t\,r^2)>0$. Factor $r(t_i)r(t_j)/\Omega$ from the Green matrix and write the remaining entries as the minimum of the two scale coordinates. Subtract consecutive rows and columns. Its determinant is the first scale value times its two successive increments, which gives \eqref{eq:minor}.
\end{proof}

\section{The cubic response and its sign}\label{sec:cubic}
At real $0<\alpha<1/2$, the $m=0$ Fourier block is scalar with potential $u+\alpha^2\D|v|^2$. Let its positive normalized radial ground be $p_\alpha$ and its ground energy $\lambda_\alpha$. Since $|v|\leq1$, every $m\ne0$ block relative to $\lambda_\alpha$ has angular lower bound $m^2-2|m|\alpha\geq1-2\alpha>0$. Thus the unloaded physical ground is the $m=0$ spin doublet.

The $m=1$ operator relative to this ground is
\begin{equation}\label{eq:P}
\begin{aligned}
P_\alpha&=h_\alpha-\lambda_\alpha+\D+2\alpha\D(v\cdot\sigma),\\
h_\alpha&=h_0+\alpha^2\D|v|^2.
\end{aligned}
\end{equation}
Use inner products conjugate-linear in the first slot. Let $z_\alpha=\trn\langle ap_\alpha,P_\alpha^{-1}bp_\alpha\rangle$. Quaternionic time reversal $T=i\sigma_2\mathcal K$, where $\mathcal K$ is complex conjugation, has $T^2=-1$ and preserves the real scalar-loaded Hamiltonian. The isolated ground remains an unsplit doublet for small real loads.

With Fourier normalization $e^{im\phi}/\sqrt{2\pi}$, multiplication by $W_\theta$ sends the ground to $m=1$ amplitude $(a+e^{i\theta}b)p_\alpha/2$ and the conjugate $m=-1$ amplitude. The second-order energy coefficient, using normalized spin trace, is
\begin{equation}\label{eq:second}
[d^2]E_\theta=-\tfrac12\trn\langle wp_\alpha,P_\alpha^{-1}wp_\alpha\rangle,
\quad w=a+e^{i\theta}b.
\end{equation}
The two self terms cancel in the conjugate difference, giving
\begin{equation}\label{eq:phase}
[d^2]\Delta=-2\sin\theta\,\operatorname{Im}z_\alpha.
\end{equation}
Here $[d^2]$ denotes a Taylor coefficient, not the second derivative, which is twice that coefficient.

\begin{lemma}[Signed cubic identity]\label{lem:cubic}
For the model in Section~\ref{sec:model},
\begin{equation}\label{eq:cubic}
[\alpha^3d^2]\Delta=2\chi\sin\theta\,J_0.
\end{equation}
\end{lemma}
\begin{proof}
Write $R_0=Q_0^{-1}$ and $B_1(t)=2\D(t)v(t)\cdot\sigma$. The cubic term with three Pauli factors in the cross-source resolvent is
\begin{equation}\label{eq:neumann}
-\alpha^3\trn\langle ap_0,R_0B_1R_0B_1R_0B_1R_0bp_0\rangle.
\end{equation}
The Pauli identity gives $\operatorname{Im}\trn[(v_1\cdot\sigma)(v_2\cdot\sigma)(v_3\cdot\sigma)]=\det[v_1,v_2,v_3]$. For ordered positions this is $\chi\det F$.

For completeness, the scalar antisymmetrization can be checked before integration. For $\ell<t_1<t_2<t_3<r$, substitution of \eqref{eq:green} gives
\begin{equation}\label{eq:antisym}
\begin{aligned}
&\sum_{\pi\in S_3}\sgn(\pi)
 K_0(\ell,t_{\pi_1})K_0(t_{\pi_1},t_{\pi_2})\\[-2pt]
&\hspace{23mm}\cdot K_0(t_{\pi_2},t_{\pi_3})K_0(t_{\pi_3},r)\\
&\hspace{9mm}=K_0(\ell,r)\det[K_0(t_i,t_j)].
\end{aligned}
\end{equation}
It follows either by expanding the six products or by the minimum-kernel row subtraction of Lemma~\ref{lem:minor}. Partition the insertion cube into its six order chambers and use the antisymmetry of the Pauli determinant. Integration over the exterior source positions in \eqref{eq:antisym} supplies $C_0$. The three factors of two supply eight, so
\begin{equation}\label{eq:z}
\operatorname{Im}z_\alpha=-\alpha^3\chi\,8C_0\I[f;u]+O(\alpha^5).
\end{equation}
There is no further $3!$: the six chambers have already been summed in \eqref{eq:antisym}.

The exact scalar reference, $p_\alpha$, and $\lambda_\alpha$ change at order $\alpha^2$. Their corrections to a zero-Pauli term have real trace; their corrections to a one-Pauli term have zero trace. Consequently none changes the imaginary cubic coefficient. Reflection $\phi\mapsto-\phi$ makes the contrast odd in $\alpha$, so the next possible strength order is five. Equations~\eqref{eq:phase} and \eqref{eq:z} prove \eqref{eq:cubic}.
\end{proof}
The cubic Green-chain and Pauli-trace mechanism has the antecedent in Ref.~\cite{tatara}; the reduction here uses the positive below-gap scalar Green kernel and its spatial-profile determinant. The antisymmetrization lies within the classical lineage of composition identities~\cite{johnson,forrester}. It makes no claim to a new general determinant identity.

\section{A uniform positive coefficient}\label{sec:positive}
Let $L_1$ denote the background-free scalar radial $m=1$ spherical Laplacian and let $K_*$ be the kernel of $(L_1+2B)^{-1}$. Since $-B\leq\lambda_0\leq B$,
\begin{equation}\label{eq:comparison}
I\leq Q_0\leq L_1+2B.
\end{equation}
Scalar semigroup comparison, integrated in time, gives the pointwise kernel inequality $K_0\geq K_*$. Thus
\begin{equation}\label{eq:sourcebound}
C_0\geq p_*^2m_Lm_Rk_{LR},\qquad
k_{LR}=\min_{S_L\times S_R}K_*>0.
\end{equation}

A different argument controls the determinant. Inverse quadratic-form order in \eqref{eq:comparison}, tested on finite combinations of interior point evaluations, gives positive-semidefinite order of the corresponding three-point Green matrices. These evaluations are continuous form-dual functionals by local one-dimensional $H^1$ regularity. For positive-definite matrices, $A\geq B>0$ implies $\det A\geq\det B$, by conjugating with $B^{-1/2}$. Therefore
\begin{equation}\label{eq:Dstar}
D_*:=\min_{J_1\times J_2\times J_3}\det[K_*(t_i,t_j)]>0
\end{equation}
is a uniform lower bound for the Green determinant on the windows. The same principal-solution factorization applies to $K_*$: its conformal expression is $-\partial_s^2+1+2B\rho^2$, with a nonnegative added potential, so its regular solutions and Wronskian are positive by the Volterra construction. Lemma~\ref{lem:minor}, continuity, and separation then give a positive minimum. Entrywise kernel comparison alone would not prove this determinant inequality.

Using $\D\geq1$ and the nonnegativity outside the windows yields the explicit constant
\begin{equation}\label{eq:jstar}
j_*=8p_*^2m_Lm_Rk_{LR}D_*\delta_F\prod_{i=1}^3\mu(J_i)>0,
\end{equation}
with $J_0\geq j_*$. Only amplitude and mass bounds and the fixed windows enter; profile derivatives need not be bounded.

\section{From susceptibility to finite readings}\label{sec:analytic}
An absolute $O(d^4)$ remainder cannot be divided by an arbitrarily small $\chi$. We first factor the exact symmetry zeros in physical Cartesian coordinates, then estimate the quotient.

\subsection{A common holomorphic cluster}
Replace $\alpha n_j$ by three Cartesian vectors $x_j$ and set $v_x=\sum_jf_jx_j$. The complex extension uses $v_x\cdot v_x$, without conjugation, in its quadratic scalar term. At zero strength, let $H_0=(-\Delta_{S^2}+u)I_2$ and write
\begin{equation}\label{eq:constants}
\begin{aligned}
\mathcal A&=H_0+B+1\geq I,\qquad L_0=2B+1,\\
M&=2+2L_0/\kappa_0,\quad D_{\max}=\max_K\D,\\
R&=\frac1{48M\sqrt{D_{\max}}},\qquad L=\frac1{16eM}.
\end{aligned}
\end{equation}
On $|\zeta-\lambda_0|=\kappa_0/2$, the spectral theorem gives
\begin{equation}\label{eq:weighted}
\norm{\mathcal A^{1/2}(H_0-\zeta)^{-1}\mathcal A^{1/2}}\leq M.
\end{equation}
Indeed $(\mu+B+1)/|\mu-\zeta|\leq1+|\zeta+B+1|/|\mu-\zeta|$, and the spectral distance is at least $\kappa_0/2$.

If every complex Cartesian component has modulus at most $R$, then $\sum f_j\leq1$ gives connection-multiplier norm at most $q=3R\sqrt{D_{\max}}=1/(16M)$. The cross form with the derivative and the full quadratic term have relative form norm at most $2q+q^2$, using $\norm{\nabla\mathcal A^{-1/2}}\leq1$, where $\nabla$ is the ordinary spherical differential. For complex phase within distance one of a real phase, disjoint source supports give $\norm{W_\theta}_\infty\leq e$. On $|d|\leq L$,
\begin{equation}\label{eq:collar}
M(2q+q^2+eL)=\frac3{16}+\frac1{256M}<\frac14.
\end{equation}
The resolvent form Neumann series is therefore convergent on the contour. The rank-two Riesz projection and the mean $E^{\rm hol}$ of its two eigenvalues are holomorphic in all these variables, with $|E^{\rm hol}-\lambda_0|\leq\kappa_0/2$. No ordering of complex eigenvalues is used. The holomorphic contrast is consequently bounded by $\kappa_0$.

For real parameters this cluster is the actual ground cluster. If $\eta=2q+q^2+eL<1/(4M)$, min--max and relative form comparison place the first two eigenvalues within $\kappa_0/8$ of $\lambda_0$, while the third is at least $\lambda_0+7\kappa_0/8$. In fact $1/(4M)=\kappa_0/[8(L_0+\kappa_0)]$ and $\lambda_0+B+1\leq L_0$. Quaternionic time reversal leaves every real scalar load invariant and enforces even multiplicity. The rank-two cluster is thus an unsplit ground doublet, so its mean is precisely the measured energy.

\subsection{Division at rank defects and phase endpoints}
If $\det[x_1\ x_2\ x_3]=0$, the vectors lie in a plane. A proper spin rotation by $\pi$ about a normal sends all $x_j$ to $-x_j$. Azimuth reflection sends the connection to its negative and $\theta$ to $-\theta$. Their combination gives
\begin{equation}\label{eq:zero}
\Delta(x,d,\theta)=0\quad\text{when }\det[x_1\ x_2\ x_3]=0.
\end{equation}
The same holds at ranks zero and one. Also $\Delta(x,d,0)=\Delta(x,d,\pi)=0$. A half-turn in azimuth makes $\Delta$ even in $d$, and reflection makes it odd under $x\mapsto-x$.

For each fixed real full-rank axis triple choose a proper triangular frame
\begin{equation}\label{eq:triangular}
\begin{gathered}
n_1=(a_1,0,0),\quad n_2=(b_1,a_2,0),\\
n_3=(b_2,b_3,a_3),\quad \chi=a_1a_2a_3.
\end{gathered}
\end{equation}
No differentiable choice of frame over all triples is needed. In that fixed frame, hold the off-diagonal components fixed. A function $F$ vanishing when any diagonal coordinate is zero obeys
\begin{equation}\label{eq:FTC}
\begin{aligned}
F(A_1,A_2,A_3)&=A_1A_2A_3\\
&\quad\times\int_{[0,1]^3}
 (\partial_1\partial_2\partial_3F)(s_1A_1,s_2A_2,s_3A_3)\dd s.
\end{aligned}
\end{equation}
This is three applications of the fundamental theorem of calculus. Apply it to the scaled Cartesian coordinates $A_i=\alpha a_i$. Contracting a diagonal coordinate cannot increase its real column norm. The zero identities extend holomorphically from real coordinates, justifying the same integral at complex $\alpha$. This constructs a bounded chosen-frame quotient; it does not assert a unique invariant holomorphic quotient on singular Gram coordinates.

Let $A_0=R/2$ and $d_0=L/2$. For $|d|\leq d_0$, evenness and the zero constant term in $d$ imply, by Cauchy estimates,
\begin{equation}\label{eq:loadquotient}
|\Delta/d^2|\leq\frac{4\kappa_0}{3L^2}.
\end{equation}
For $|\alpha|\leq A_0$, each of the three Cartesian derivatives in \eqref{eq:FTC} costs at most $2/R$. The phase derivative costs at most one because the complex phase collar has radius one. Finally a function $g$ vanishing at both $0$ and $\pi$ satisfies
\begin{equation}\label{eq:sine}
|g(\theta)|\leq\min(\theta,\pi-\theta)\sup|g'|
\leq\tfrac\pi2\sin\theta\sup|g'|.
\end{equation}
Thus the factored quotient
\begin{equation}\label{eq:Phi}
\Phi=\frac{\Delta}{\alpha^3\chi\sin\theta\,d^2}
\end{equation}
is holomorphic in $\alpha,d$ through their zero values and bounded by
\begin{equation}\label{eq:Bnorm}
B_\Phi=\frac{16\pi\kappa_0}{3R^3L^2}.
\end{equation}
For singular axes the chosen-frame integral is enough; the physical statement there is the exact zero \eqref{eq:zero}.

\subsection{Closing the sign estimate}
The quotient is even in $\alpha$ and $d$, and its constant coefficient is $2J_0$ by Lemma~\ref{lem:cubic}. For $x=|\alpha|/A_0\leq1/2$ and $y=|d|/d_0\leq1/2$, its two-variable Cauchy series gives
\begin{equation}\label{eq:remainder}
|\Phi-2J_0|\leq\frac{16}{9}B_\Phi(x^2+y^2).
\end{equation}
Indeed the full coefficient sum is bounded by $B_\Phi\{[(1-x^2)(1-y^2)]^{-1}-1\}$, which has the stated upper bound. Set
\begin{equation}\label{eq:radii}
s_* =\min\left(\frac12,\sqrt{\frac{9j_*}{32B_\Phi}}\right),\quad
\alpha_*=A_0s_*,\quad d_*=d_0s_*.
\end{equation}
Then the error in \eqref{eq:remainder} is at most $j_*$, and $2J_0+r\geq j_*>0$. This proves Theorem~\ref{thm:main}, including \eqref{eq:factored}. These are conservative analytic existence bounds, not an optimized operating point or a numerical feasibility certificate.

\section{Smooth profiles with the wrong sign}\label{sec:negative}
The next construction keeps nonnegativity, equal masses, full overlap, and stochastic order, while reversing the same functional.

\begin{theorem}[Stochastic order does not fix the sign]\label{thm:negative}
For one admissible choice of profile and exterior-source intervals, there exist smooth nonnegative profiles with $\sum_jf_j\leq1$, equal radial masses, strictly increasing radial centroids, and first-order stochastic ordering of their normalized radial measures, all with the same six-component support, for which $J_0<0$ at $u=0$. For every fixed nonzero $\chi$ and $0<\theta<\pi$, sufficiently small positive $\alpha,d$ yield $\sgn\Delta=-\sgn\chi$.
\end{theorem}
\begin{proof}
For this example choose $K=[\pi/6,5\pi/6]$, $S_L=[\pi/12,\pi/8]$, and $S_R=[7\pi/8,11\pi/12]$. Choose any nonzero smooth nonnegative source shapes supported there and bounded by one, with $m_L,m_R$ below their positive radial masses. This is an existential choice, not a construction in every preassigned $K$.

For $u=0$, $p_0=1/\sqrt2$, $\lambda_0=0$, $q(t)=\tan(t/2)$, $r(t)=\cot(t/2)$ and $\Omega=2$. Writing $x=\tan(t/2)$, the Green kernel and insertion weight are
\begin{equation}\label{eq:free}
K_0(t,s)=\frac{\min(x,y)}{2\max(x,y)},\qquad
\D(t)=\frac{(1+x^2)^2}{4x^2}.
\end{equation}
Choose $x_i=(1/3,1/2,2/3,1,3/2,2)$, $t_i=2\arctan x_i$, and column probabilities $P_{ij}=R_{ij}/12$, where
\begin{equation}\label{eq:table}
R=\begin{pmatrix}3&3&1\\3&2&2\\1&1&1\\3&2&3\\1&3&2\\1&1&3\end{pmatrix},\quad
\text{cumulative }R=\begin{pmatrix}3&3&1\\6&5&3\\7&6&4\\10&8&7\\11&11&9\\12&12&12\end{pmatrix}.
\end{equation}
Each column sums to twelve. The cumulative columns satisfy $F_1\geq F_2\geq F_3$, so the laws are ordered from left to right in first-order stochastic order. Each adjacent inequality is strict on an interval, which gives strict ordering of the expected geodesic coordinate $t$.

The ordered atomic functional is a finite rational sum:
\begin{equation}\label{eq:atom}
\begin{aligned}
\I_{\rm atom}
&=\sum_{i<j<k}\det[K_0(t_\ell,t_m)]_{\ell,m\in\{i,j,k\}}
\\
&\qquad\cdot\det(P_{\{i,j,k\},:})\prod_{\ell\in\{i,j,k\}}\D(t_\ell)\\
&=-\frac{87934259825}{17832200896512}<-0.0049312.
\end{aligned}
\end{equation}
There are twenty terms. The supplement verifies this exact fraction with integer rational arithmetic, not a floating-point sign test.

Let $k_\varepsilon$ be the normalized even $C^\infty$ probability bump proportional to $\exp[-1/(1-(t/\varepsilon)^2)]$ for $|t|<\varepsilon$, and zero elsewhere. Its height is at most $2/\varepsilon$: the unscaled normalization integral is at least $e^{-4/3}$ on $[-1/2,1/2]$, whereas the peak is $e^{-1}$. Put
\begin{equation}\label{eq:smooth}
\varepsilon=10^{-6},\quad c_\varepsilon=\varepsilon/4,\quad
f_j(t)=\frac{c_\varepsilon}{\sin t}\sum_{i=1}^6P_{ij}k_\varepsilon(t-t_i).
\end{equation}
All closed $\varepsilon$-neighborhoods lie strictly inside $K$ and are mutually disjoint; both source supports remain strictly exterior. Each column is positive at each bump, so the three supports coincide and each has six components. Since the largest row sum of $P$ is $2/3$ and $\sin t\geq1/2$ there,
\begin{equation}\label{eq:height}
\sum_jf_j\leq\frac\varepsilon4\frac23\frac2\varepsilon\,2=\frac23.
\end{equation}
The radial measures $f_j\dd\mu$ have mass $c_\varepsilon$. Their normalized laws are the atomic laws convolved with the same even bump. Common convolution preserves stochastic order by averaging the CDF inequalities, and evenness preserves the means. The geodesic centroids are approximately $1.23172234$, $1.35114595$, and $1.58004608$.

To certify the continuum sign, define $\mathcal W(t_1,t_2,t_3)$ as the sign of the sorting permutation times $\det[K_0(t_i,t_j)]\prod_i\D(t_i)$. Set it to zero on collisions. The determinant vanishes there, so $\mathcal W$ is continuous. On each order chamber in $[\pi/6,5\pi/6]^3$,
\begin{equation}\label{eq:lipschitzbounds}
\begin{gathered}
K_0\leq\tfrac12,\quad|\partial_tK_0|\leq1,\quad
|\partial_i\det K_0[3]|\leq3,\\
0\leq\det K_0[3]\leq\tfrac18,\quad
\D\leq4,\quad|\D'|\leq16.
\end{gathered}
\end{equation}
The determinant derivative bound follows from its six products; in each product at most two factors involving the differentiated point can vary. Hadamard's bound gives $\det K_0[3]\leq(1/2)^3$. Therefore each coordinate Lipschitz constant is at most
\begin{equation}\label{eq:Lip}
3\cdot4^3+\tfrac18\cdot16\cdot4^2=224.
\end{equation}
A coordinate line crosses only finitely many collision planes, and continuity extends this bound across them.

Expanding the profile determinant and partitioning into order chambers shows that $\I/c_\varepsilon^3$ is the expectation of $\mathcal W$ under three independent samples from the three normalized profile laws. There is no additional factorial. Coupling each smoothed sample to its atom shifts each coordinate by at most $\varepsilon$. Hence
\begin{equation}\label{eq:smoothingbound}
\left|\frac{\I[f;0]}{c_\varepsilon^3}-\I_{\rm atom}\right|
\leq672\varepsilon=0.000672.
\end{equation}
Equations~\eqref{eq:atom} and \eqref{eq:smoothingbound} prove $\I[f;0]/c_\varepsilon^3<-0.0042592$. Any positive exterior sources give $C_0>0$, so $J_0<0$. The analytic factorization in Section~\ref{sec:analytic} does not require the positive-determinant hypothesis. For these fixed profiles, choose $\alpha,d$ sufficiently small that $|r|<|J_0|$. The bracket in \eqref{eq:factored} is negative, proving the finite-energy assertion.
\end{proof}
Figure~\ref{fig:negative} displays the exact discrete inputs and the certified smoothing margin. The small mass scale is deliberate; no practical signal magnitude is claimed. A connected-support counterexample is not asserted.

\begin{figure}[tb]
\centering\includegraphics[width=\columnwidth]{stochastic_obstruction.pdf}
\caption{The wrong-sign construction. Top: the three atomic cumulative distributions in \eqref{eq:table}, already ordered $F_1\geq F_2\geq F_3$. Bottom: the exact atomic functional and the analytic smoothing interval of radius $672\varepsilon$ for $\I/c_\varepsilon^3$. The whole interval is negative. This is a certified smoothing bound, not an eigenvalue calculation.}\label{fig:negative}
\end{figure}

The converse comparison of hypotheses also fails. Normalize the moment profiles $\beta z^{j-1}$ to equal mass and choose a common small scale to preserve $\sum f_j\leq1$. Call the resulting profiles $g_j$. Their normalized laws are strictly stochastically ordered, but the even cyclic column permutation $(g_2,g_3,g_1)$ preserves every third-order determinant and positive window witness while breaking the labeled order $F_1\geq F_2\geq F_3$. Thus the two conditions are incomparable.

There is also an exact null example. If $f_1=f_2=f_3=\beta/3$, the connection has one constant axis proportional to $n_1+n_2+n_3$. Spin reversal combined with azimuth reflection makes $\Delta=0$, even when the labeled triple has $\chi\ne0$. Thus arbitrary labeling of overlapping profiles cannot by itself define an observable chirality sign.

\section{Observation limits and evidence}\label{sec:scope}
\subsection{Noise and calibration}
Suppose each energy measurement has error at most $\eta$, and each implemented entire scalar potential differs from its target by a bounded multiplication operator of norm at most $\epsilon$. The variational principle gives an energy shift at most $\epsilon$, hence contrast error at most $2(\eta+\epsilon)$. Within Theorem~\ref{thm:main}, a sufficient prior margin is
\begin{equation}\label{eq:noise}
\alpha^3|\chi|\sin\theta\,j_*d^2>2(\eta+\epsilon).
\end{equation}
Alternatively, $|\Delta_{\rm measured}|>2(\eta+\epsilon)$ certifies its sign; otherwise one must abstain. Arbitrarily small chirality or phase cannot have a uniform finite-noise guarantee. A connection or profile perturbation changes first-order differential terms and is not covered by this elementary scalar-potential error estimate. Inter-query drift needs its own bound.

The source orientation, identical conjugate shapes, amplitude and mass bounds, geometry, and determinant witness are part of the model. We do not recover arbitrary profile functions or all three axes. A separate calibrated four-query full-axis-orbit theorem in the research record assumes exactly known profiles, strength, scalar zero, and geometry. It must not be conflated with this unknown-profile sign theorem. Likewise, a separate ordered disjoint-pulse argument covers strengths $0<\alpha\leq a_{\max}<1/2$ with a sufficiently small load. Its all-order positivity does not transfer to overlap. Neither separate theorem is required for the proof given here.

Connection-Laplacian inverse results based on local hyperbolic boundary data, such as the theorem of Kurylev, Oksanen, and Paternain~\cite{kurylev}, use substantially richer observations. Two scalar ground energies under the stated model do not provide an analogous general inverse theorem.

\subsection{Reproducibility and formal scope}
The editable supplement includes the manuscript, vector figures and their generating script, the fourteen inspected literature texts with version and access ledgers, the qualified source derivations, and independently implemented rational checks. Thirteen literature items are research papers or preprints; Ref.~\cite{forrester} is a historical review used for attribution, not an original primary source. Versioned author manuscripts are distinguished from journal records.

The exact checker compares 216 direct cubic position words with twenty ordered determinant terms, verifies the Green identity and cumulative inequalities, and evaluates the rational smoothing upper bound. These checks test finite algebra and the constants in an analytic estimate. They are not a continuum eigensolver, an interval-enclosed operating point, or a replacement for the written proof. The figures do not report measured or simulated ground energies.

The spherical domain, pole realization, source normalization, overlap coefficient, and finite-load analytic proof are not claimed fully formalized in Lean. A separate scoped Lean~4.35.0 supplement freshly checks the symbolic Green and Vandermonde algebra, the complete twenty-term atomic functional and 216-word scalar normalization, the finite cumulative table, and scalar smoothing and parameter bounds. In particular, the elementary two-variable coefficient bound is proved for all real inputs in its stated square, rather than checked only on a grid. Fifty-five theorem declarations pass an axiom audit, and three deliberately false controls are rejected. The smoothing estimate, analytic factorization, and spectral identification remain external premises where used; the supplement does not certify the entire spherical overlap theorem or smooth counterexample. Historical regular ordered-pulse results remain separate.

Project records retain an unresolved archival gap in authoritative merged early-stage transports and native ancestry records. The present proof is self-contained and does not invoke missing early documents as theorem dependencies; it does not repair that provenance gap. The targeted literature comparison found no inspected work combining this precise two-energy model, overlap determinant criterion, relative finite-load bound, and smooth stochastic-order obstruction. That bounded search is not priority or novelty clearance.

\section{Conclusion}
The two-energy contrast is governed at leading order by a Green-weighted ordered profile determinant. A nonnegative determinant class with a quantitative positive witness yields a uniform chirality sign for sufficiently small positive strength and load. Exact symmetry zeros make the analytic remainder relative to chirality and phase before either approaches zero. Smooth first-order-stochastically-ordered profiles can nevertheless reverse the sign, even with equal masses and coincident support. The theorem supplies one sufficient determinant condition; the example shows that first-order stochastic order alone does not control this functional. Neither necessity nor full total positivity is asserted.

\balance
\begingroup
\raggedright

\endgroup

\end{document}